\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=1.0in,right=1.0in,top=0.93in,bottom=0.93in]{geometry}
\usepackage{graphicx,xcolor,fancyhdr,caption}
\definecolor{ink}{HTML}{253C49}
\definecolor{sea}{HTML}{126864}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\relax\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\hypersetup{pdftitle={What longitudinal equilibrium work identifies in a qubit network},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm I}
\newcommand{\ii}{\mathrm i}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\numberwithin{equation}{section}
\title{\vspace*{-2.4em}\sffamily\bfseries\color{ink}What longitudinal equilibrium work\\[1pt] identifies in a qubit network}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
What can equilibrium work reveal about a two-local qubit Hamiltonian when only longitudinal fields can be varied? At one known positive temperature, exact work on any open field set determines the characteristic polynomial for all fields, up to an energy shift. On every connected labelled graph with at least three sites, a generic Hamiltonian is locally identifiable modulo on-site longitudinal rotations. Under explicit nonvanishing conditions, any diagonal unitary that preserves two-locality is a product of on-site unitaries up to phase. In contrast, a triangle with no intrinsic transverse fields admits an additional continuous parity gauge. Global identification up to rotations and simultaneous complex conjugation reduces to two open three-site classifications. A finite boundary field bounds the forward error in patch work independently of bath size for fixed boundary size and coupling bound. Finally, we exhibit locally regular three-site paths with coefficient separation of order $\epsilon$ modulo gauge, but work differences at most of order $\epsilon^2$ uniformly over all fields. Nonzero transverse fields and separated edge singular values alone therefore do not ensure a uniformly Lipschitz inverse.
\end{abstract}

\section{A dimer that work cannot distinguish}
Consider two spins with arbitrary one- and two-spin interactions. Change their Hamiltonian by conjugating with $U_\gamma=\exp(\ii\gamma Z_1Z_2)$. This unitary commutes with independent fields on $Z_1$ and $Z_2$. All spectra in those fields agree before and after the change. So do both magnetizations, at every temperature. Yet $X_1$ is carried to $\cos(2\gamma)X_1-\sin(2\gamma)Y_1 Z_2$. A one-spin coupling has become partly a two-spin interaction. The sum of squared one-spin coefficients, invariant under products of on-site rotations and conjugation, changes for this example and therefore for generic coefficients at a fixed angle with $\sin(2\gamma)\ne0$.

Attach a third spin with an $X_2X_3$ interaction. The same conjugation now introduces a $Z_1Y_2X_3$ term, which is not allowed in a two-local Hamiltonian. The issue is not whether spectra move under a field. It is whether the restriction to two-body interactions is sufficient to rule out every indistinguishable change. We answer this locally at generic points. We answer it globally for diagonal changes of basis under simple explicit hypotheses. Whether the spectra themselves force every competing model to arise by those means, possibly after complex conjugation, remains open.

\paragraph{The observation.}
Let $G=(V,E)$ be a known finite simple graph on labelled qubits. Write $X,Y,Z$ for the Pauli matrices in the computational basis. The traceless real parameter space is
\[
\cL_G=\operatorname{span}_{\R}
  \{\sigma_i^a,\ \sigma_i^a\sigma_j^b: i\in V,\ ij\in E,\ a,b\in\{x,y,z\}\},
\qquad p=3|V|+9|E|.
\]
All coefficients are real in this Hermitian basis. The matrices need not be real, commuting, or number conserving. Set $D(h)=\sum_i h_i Z_i$. At known $0<\beta<\infty$, define
\[
 F_H(h)=-\beta^{-1}\log\tr e^{-\beta(H+D(h))},\qquad
 W_H(h)=F_H(h)-F_H(0).
\]
This work is accessible by integrating longitudinal magnetization. Cyclicity of the trace in the derivative of the exponential gives $\partial_{h_i}F_H(h)=\langle Z_i\rangle_{H+D(h)}$, and integration along $s\mapsto sh$ gives $W_H(h)$. The model assumes equilibrium, calibrated fields and readout, and knowledge of the site labels. There is no transverse drive, time series, or resolved-level measurement. No rate of equilibration is assumed or proved.

\paragraph{Unavoidable equivalences.}
Adding a scalar does not change work. It is removed by our trace convention. Let $\mathcal G$ be the group of on-site $Z$ rotations $U=\bigotimes_i e^{\ii\alpha_iZ_i}$ together with one simultaneous entrywise complex conjugation $H\mapsto\bar H$. Each transformation preserves every work value. Separate conjugations of disconnected components also preserve work, so connectedness matters. Site permutations are not gauge transformations in the labelled experiment.

\paragraph{Results and strategy.}
For arbitrary Hermitian $H$, the whole polynomial $\det(\lambda\id-H-D(h))$ is encoded in ideal one-temperature work (Section~\ref{s:pencil}). We then compute exact moment minors for a path and a triangle and transfer their tangent kernels to every connected graph by isolating induced triples (Section~\ref{s:local}). In the finite diagonal problem, assuming both double-flip amplitudes are nonzero on each edge, the interaction graph forces a phase function on all bit strings to depend, after normalization, on a single parity parameter. The single-spin flips detect that parameter, except on particular strata. We give an exact triangle example (Section~\ref{s:phase}). Sections~\ref{s:patch} and~\ref{s:glue} address the finite reduction: pinning controls work on a patch, and a polynomial of an edge tensor makes conjugation choices on overlapping patches agree. The finite classification inside each patch remains a hypothesis, not a consequence of tangent rank. Section~\ref{s:visibility} gives an obstruction to a uniform inverse even when the tangent rank is maximal. Generic below means off a proper real algebraic set in the indicated finite parameter space unless explicitly qualified.

\section{One-temperature work and the entire spectral pencil}\label{s:pencil}
\begin{theorem}\label{th:pencil}
At any fixed $0<\beta<\infty$, for Hermitian $H,H'$ on $n$ labelled qubits, equality of $W_H$ and $W_{H'}$ on a nonempty open real field set is equivalent to equality of their characteristic pencils after a scalar shift of one Hamiltonian. The shift vanishes when their traces agree. On a fixed-trace affine space the two maps also have the same differential kernel.
\end{theorem}
\begin{proof}
The free energy is real analytic in real fields because the partition function is positive. Work equality thus yields $F_H(h)-F_{H'}(h)=c$ everywhere. Replace $H'$ by $H'+c\id$ to obtain exact equality of free energy. Index basis vectors by $x\in\{-1,1\}^n$. Away from finitely many hyperplanes the numbers $d_x=v\cdot x$ are distinct. The eigenvalue of $D(v)+sH$ continuing $d_x$ is analytic near $s=0$ by the simple-root implicit function theorem. Consequently for sufficiently large $t>0$ the corresponding branch of $tD(v)+H$ has the convergent Laurent expansion
\[
 L_x(t;H,v)=td_x+\sum_{k\ge0}r_{k,x}(H,v)t^{-k}.
\]
At each order the implicit polynomial equation determines its next coefficient by division by $\prod_{y\ne x}(d_x-d_y)$; hence each coefficient is rational in $v$ on the nonresonant set. It is differentiable in the entries of $H$ there.

For fixed $x$ the open cone $\{v:\ v_ix_i<0\ \forall i\}$ makes $x$ the unique minimum. Choose a nonresonant direction in this cone. The difference from every other branch grows at least linearly in $t$, since the leading slopes have a positive gap. Factoring the lowest Boltzmann weight out of the trace yields $F_H(tv)=L_x(t;H,v)+O(e^{-a t})$ for some $a>0$. Thus the lowest branches for $H$ and the shifted $H'$ differ by an exponentially small term on this cone. A convergent power series in $1/t$ with this decay has every coefficient zero. Each $r_{k,x}$ therefore agrees on the cone and, by rational identity, at every nonresonant $v$. Repeating for every $x$ identifies all branches along each nonresonant ray for sufficiently large $t$. The characteristic polynomials on a fixed ray agree as polynomials in $(\lambda,t)$ and hence for every $t$. Varying $v$ gives the polynomial identity. Tracing the shifted identity fixes $c$. Conversely the spectrum at each $h$ gives the partition sum, and a constant energy shift cancels in work.

For the differential let $B$ be the parameter increment. Subtract the scalar $\partial_B F_H(0)$ from $B$ if the work differential vanishes. The resulting free-energy differential vanishes for every field. On an exposing ray it is the Gibbs average of the eigenvalue derivatives; every derivative is bounded by $\norm B_{\rm op}$ at simple spectrum. Thus it differs exponentially little from the lowest branch derivative. The differentiated convergent Laurent expansion, justified by joint analyticity of the simple root in $s$ and the increment parameter, has rational coefficients in $v$. The same continuation proves vanishing of every branch derivative on nonresonant rays at large $t$, hence of the polynomial differential. Conversely a vanishing pencil differential gives zero derivatives of all simple eigenvalues along the large-field rays. There the derivative of the free energy vanishes, and analyticity along each ray and in $h$ gives its vanishing everywhere. The trace coefficient of the pencil differential removes the subtracted scalar when $\tr B=0$.
\end{proof}

The first coefficients already illustrate the distinction between magnitude and phase:
\begin{equation}\label{eq:magn}
 r_{0,x}=H_{xx},\qquad
 r_{1,x}=\sum_{y\ne x}\frac{|H_{xy}|^2}{v\cdot(x-y)} .
\end{equation}
These expressions follow by solving for the first eigenvector correction in the orthogonal complement of $x$. For fixed $x$, distinct $y$ flip distinct sets of coordinates, so their denominators are nonproportional linear forms. To isolate one magnitude, multiply $r_{1,x}$ by its denominator and evaluate at a point on the corresponding hyperplane where the remaining denominators are nonzero. The result is $|H_{xy}|^2$. The diagonal values in \eqref{eq:magn} are determined in the chosen energy-shift convention. At the next order the analogous argument no longer separates all contributions: for disjoint flip sets with gap forms $L_S,L_T$, one has $L_{S\cup T}=L_S+L_T$ and hence
\[
 \frac{1}{L_S L_T}=
 \frac{1}{L_S L_{S\cup T}}+\frac{1}{L_T L_{S\cup T}}.
\]
Extracting all coefficients from exponentially precise asymptotics is an information argument, not a reconstruction algorithm with a noise guarantee.

\section{Generic local rigidity on a connected graph}\label{s:local}
\begin{theorem}\label{th:local}
For every connected $G$ on $n\ge3$ vertices there is a nonempty Zariski open set of $\cL_G$ on which the kernel of the work differential is exactly
\[
 \left\{\ii\Big[\sum_{i=1}^n \alpha_i Z_i,H\Big]:\alpha_i\in\R\right\}.
\]
Its dimension is $n$, and work is locally injective on a transverse gauge slice.
\end{theorem}

\paragraph{The two finite witnesses.}
Write $P_a$ for the Pauli words in the following order. First list the sites in numerical order, each with letters $X,Y,Z$. Next list the edges $12,23$ and, for the triangle, $13$, with the ordered pair of letters running lexicographically in the alphabet $(X,Y,Z)$. Index the resulting words by $a=0,\ldots,p-1$. Let $\theta_a=((7a+3a^2+5)\bmod 9)-4$, replacing $0$ by $2$, and put $H=\sum_a\theta_aP_a$. In the following field order set
\begin{align*}
 \mathcal D=\{&(0,0,0),(1,2,3),(-2,1,4),(3,-1,2),\\
              &(2,3,-2),(-3,2,1),(1,-3,-2),(4,1,-3)\}.
\end{align*}
Use the moments $m=2,\ldots,8$, which are polynomial functions of the characteristic coefficients at each field. The $56\times p$ Jacobian has entries
\[
 J_{(h,m),a}=m\tr\big(P_a(H+D(h))^{m-1}\big).
\]
The integers in Table~\ref{tab:rank} are obtained without rounding. Order the 56 rows by the displayed fields from left to right, running $m=2,\ldots,8$ inside each field. The following rule now specifies a pivot minor uniquely. At each column, select the first available nonzero row after reducing modulo $1000003$, swap into pivot position, divide the pivot row by its leading element and eliminate below it. Record the original row label of each pivot and its column, in pivot order. Take the determinant of the submatrix of the \emph{original} Jacobian using those rows and columns. Both primes below give the same row and column selections. An independent calculation with real and imaginary integer matrix pairs reproduced the entire Jacobian modulo each prime.

\begin{table}[htb]
\centering\small
\begin{tabular}{lrrrr}
\toprule Model & $p$ & Minor size & Mod $1000003$ & Mod $1000033$\\
\midrule
Three-site path &27&24&972938&798187\\
Three-site triangle &36&33&138878&879939\\
Transverse-free triangle &30&26&551269&764611\\
\bottomrule
\end{tabular}
\caption{Exact nonzero minors. The last line uses the different coefficients in Section~\ref{s:phase}.}\label{tab:rank}
\end{table}

The lower bounds are exact because a nonzero residue proves a nonzero integer determinant. The work kernel equals the pencil kernel on our traceless space by Theorem~\ref{th:pencil}. The latter is contained in the kernel of these finitely many moment rows. On the other hand the rotation directions $\ii[Z_i,H]$ annihilate the entire pencil, not just those rows. At the first two witnesses the transverse one-body field at every site is nonzero, so these three directions are independent by projection to the one-body terms. The polynomial lower bounds and the gauge upper bounds therefore agree on a dense open set on each triple. Nothing in this calculation bounds the number of distinct global orbits.

\begin{proof}[Proof of Theorem~\ref{th:local}]
Choose any connected induced triple $S$ and fix an exterior spin configuration $z$. Its compression $H_{S,z}=\langle z|H|z\rangle$ is a Hamiltonian on the triple up to an exterior scalar. To see that vanishing of the full-pencil derivative implies vanishing of the derivative of its conditional pencil, give the exterior a longitudinal field $tv$ with distinct configuration energies $d_y$. Write $\lambda=td_z+\mu$ and $d=8$ for the internal dimension. In the determinant
\[
 \det\!\big((td_z+\mu)\id-tD_{S^c}(v)-D_S(h)-H\big)
\]
the coefficient of $t^{2^n-d}$ is
\[
 \bigg(\prod_{y\ne z}(d_z-d_y)^d\bigg)
 \det\big(\mu\id-D_S(h)-H_{S,z}\big).
\]
Indeed every nonzero diagonal exterior factor must be selected in that highest-degree term, leaving exactly the block at $z$. This polynomial operation commutes with taking the $H$ differential. In particular the trace part of a compressed perturbation vanishes when the full pencil differential does. By Theorem~\ref{th:pencil} we may start with vanishing work derivative instead.

For each fixed $(S,z)$, removing its scalar, the restriction onto the internal parameter space is surjective: choose all intrinsic triple terms freely and set the exterior terms to zero. Thus the inverse image of the triple's good set (the selected minor is nonzero and each transverse one-body field is nonzero) is nonempty Zariski open. The intersection of the finitely many good sets and the conditions used below is still dense and open. On it the finite rank calculation implies the compressed perturbation equals a rotation commutator on each triple.

For an edge $ij$ put $A=(J_{ij}^{ab})_{a,b=x,y}$, its real transverse block. Its infinitesimal change under the on-site rotations belongs to the span of $\Omega A,A\Omega^T$, where $\Omega$ is the generator of planar rotations; an overall sign or factor two amounts to choosing angle units. The two matrices are independent if $A$ has unequal singular values. Indeed dependence, since their Frobenius norms agree, forces $\Omega A=\pm A\Omega$. Solving that identity gives a conformal or anticonformal matrix, with equal singular values. Unequal singular values on each edge are dense open sufficient conditions. Explicitly, the same equation $\delta A=\omega_i\Omega A+\omega_jA\Omega^T$ holds for every patch containing the edge, with a common angle convention. Neither side changes with the exterior configuration. Independence of its two generator matrices therefore determines the ordered pair $(\omega_i,\omega_j)$ uniquely. Incident edges are contained in their common three-vertex induced subgraph. Each edge belongs to such a triple, since $G$ is connected and $n\ge3$. The angle inferred at any site is therefore independent of the edge, patch, and exterior assignment.

An exterior rotation generator has zero compressed commutator, since the exterior basis state is its eigenvector. An interior generator commutes with compression. Hence we may subtract the resulting global commutator from the perturbation. The residual compressions vanish modulo scalars, so every two-body coefficient vanishes by taking a patch with that edge internal. Its remaining one-body coefficients then vanish by pinning a triple containing the site. Conversely the global commutators are in the kernel by invariance. Nonzero transverse one-body fields ensure dimension $n$. On a local slice of dimension $p-n$ one can select $p-n$ independent pencil coefficient differentials. The ordinary inverse function theorem on this slice yields local uniqueness there, and ideal work equality implies pencil equality.
\end{proof}

\section{Finite diagonal gauges and an exceptional triangle}\label{s:phase}
A matrix can have the same field-dependent spectrum as another without a common field-independent intertwiner. We consider the narrower question in which such an intertwiner is known to be diagonal.

\begin{theorem}\label{th:diag}
Let $G$ be connected, $n\ge3$, and $H\in\cL_G$. Suppose that on every physical edge both two-spin transitions $00\leftrightarrow11$ and $01\leftrightarrow10$ have nonzero amplitudes. Suppose also that at least one site has a nonzero intrinsic $X$ or $Y$ field. If $U$ is computational-basis diagonal and $UHU^\dagger\in\cL_{K_n}$, then $U$ is a product of on-site diagonal unitaries up to a scalar phase. In particular its action preserves the original support class. The same conclusion holds starting from $\bar H$.
\end{theorem}
\begin{proof}
Write $U_{xx}=u_x$ with $x\in\{0,1\}^n$. Left multiplication by a scalar and a product of on-site diagonal phases preserves two-locality of the target. Make this change to normalize $u_0=u_{e_i}=1$. For an edge $ij$ the exchange transition between $y+e_i$ and $y+e_j$ cannot depend on the exterior bits of $y$ (here $y_i=y_j=0$). It is nonzero and is multiplied by their phase ratio. At $y=0$ that ratio is one, so $u_{y+e_i}=u_{y+e_j}$ for every exterior configuration. The phase is invariant under interchanging the two coordinates on each edge. Transpositions on the edges of a connected graph generate all permutations: along a path one can transfer a transposition by conjugation. Hence $u_x=a_{|x|}$ depends only on Hamming weight, and $a_0=a_1=1$.

The nonzero pair-creation transition has the same independence of all exterior bits. Its phase ratio is $a_{k+2}/a_k$ at exterior weight $k$, and has value $\tau=a_2$ at $k=0$. Thus
\[
 a_k=\tau^{\lfloor k/2\rfloor},\qquad |\tau|=1 .
\]
Up to an on-site phase depending linearly on $k$, this is a phase depending only on its parity. No logarithms of the original phases have been taken.

For a single flip at $i$, take the entry from row bit zero to column bit one with other coordinates fixed. With $z_j=(-1)^{x_j}$ it has the affine form $a_i+\sum_{j\sim i}b_{ij}z_j$, where $a_i=h_i^x-\ii h_i^y$ uses the intrinsic one-site coefficients, not a controllable transverse field. The normalized $U$ multiplies this entry by one at even exterior weight and by $\tau^{-1}$ at odd weight. That multiplier is
\[
 \frac{1+\tau^{-1}}2+\frac{1-\tau^{-1}}2\prod_{j\ne i}z_j .
\]
The coefficient of the full exterior monomial after multiplication is $(1-\tau^{-1})a_i/2$. Because $n-1\ge2$, no original affine term contributes to the full monomial, and multiplying the full monomial by a linear term in $z_j$ removes that factor. An all-two-local target has no such coefficient. A nonzero $a_i$ forces $\tau=1$ and eliminates the entire normalized phase. The assumptions are unaffected by complex conjugation.
\end{proof}

\paragraph{The missing transverse field changes the answer.}
Let $\cT\subset\cL_{K_3}$ consist of all two-body terms and the three single-site $Z$ terms, with no intrinsic single-site transverse terms. It has dimension $30$. Put $P=Z_1Z_2Z_3$.
\begin{proposition}\label{th:exception}
The family $e^{\ii\gamma P}$ preserves $\cT$ and leaves the entire labelled pencil isospectral at every field. In $\cT$ the generic infinitesimal kernel has dimension four: the on-site rotation directions and $\ii[P,H]$. Generically the finite family is not contained in a single on-site and conjugation orbit.
\end{proposition}
\begin{proof}
A term with zero or two transverse factors commutes with $P$. For a mixed term $T$ (one transverse factor, one $Z$),
\[
 e^{\ii\gamma P}T e^{-\ii\gamma P}
 =\cos(2\gamma)T+\ii\sin(2\gamma)PT .
\]
On three sites $\ii PT$ is another mixed two-body term. For instance $X_1Z_2$ is mapped to $-Y_1 Z_3$ at $\gamma=\pi/4$. Every control commutes with the unitary. These statements alone do not prove that its action is inequivalent to site rotations.

For a concrete certificate, use three $Z$ coefficients $(-3,-3,4)$ and the following coupling matrices in $X,Y,Z$ order:
\[
 J_{12}=\begin{pmatrix}-3&4&4\\2&-1&1\\5&-1&-3\end{pmatrix},\quad
 J_{23}=\begin{pmatrix}-1&5&-4\\4&2&-1\\-1&3&3\end{pmatrix},\quad
 J_{13}=\begin{pmatrix}3&-4&-2\\-3&-1&4\\4&5&2\end{pmatrix}.
\]
At $\gamma=\pi/4$ the signed Pauli permutation just described changes
$(\norm{J_{12}}_F^2,\norm{J_{23}}_F^2,\norm{J_{13}}_F^2)$ from $(82,82,100)$ to $(76,122,66)$. Orthogonal changes of local frames, including global conjugation, preserve these three quantities separately. Figure~\ref{fig:triangle} displays these labelled invariants. The inequality of norms is a nonzero polynomial test, hence holds generically on this sector. Using these same coefficients, the eight fields above and the 30-word basis obtained by deleting the six transverse one-body columns from the earlier triangle order, the final line of Table~\ref{tab:rank} gives a nonzero 26-row minor. At this witness the four coefficient vectors from $\ii[Z_j,H]$ and $\ii[P,H]$ have rank four modulo both listed primes and annihilate all rows. Generically this independence bounds the rank above by $26$, while the minor bounds it below by $26$. This accounts for the full tangent kernel \emph{in the sector}, not for the number of disconnected components of a fibre.
\end{proof}
\begin{figure}[tbp]
\centering\includegraphics[width=0.98\linewidth]{figures/triangle.pdf}
\caption{\textbf{Isospectral triangles need not have the same edge strengths.} Edge labels are the exact squared Frobenius norms $\norm{J_{ij}}_F^2$ for the transverse-free witness in Proposition~\ref{th:exception}. On-site rotations and simultaneous conjugation preserve each labelled edge norm; the parity rotation does not. This example belongs to the exceptional sector, not the generic full triangle.}\label{fig:triangle}
\end{figure}
Exterior terms which act on the triangle only by $\id$ or $Z$ commute with $P$. Thus a connected attachment through such terms does not break this exact equivalence. The triangle is not a path: parity conjugation can move a mixed term onto the absent leaf-to-leaf edge. Nor need higher locality help. On a three-site chain the product of controlled-$Z$ gates on its two edges commutes with all longitudinal controls and maps the central $X_2$ of a transverse paramagnet to $Z_1X_2Z_3$. If three-local targets are admitted, these models have indistinguishable work. Exact support assumptions are substantive.

\section{Isolating a patch by finite longitudinal fields}\label{s:patch}
The compression in Theorem~\ref{th:local} was an operation on an exact polynomial, not an instruction to remove physical spins. Here the exterior stays in the Gibbs state. Let $S$ be the patch, $B$ its exterior vertex boundary and $E$ the rest. Choose a configuration of $B$ with signs $s_j$. Write $A=S\cup E$ and
\[
 N_B=\sum_{j\in B}\frac{\id-s_jZ_j}{2},\qquad
 H_t=\id_B\otimes H_A+tN_B+V,\qquad
 H_{00}=H_A+\langle 0_B|V|0_B\rangle .
\]
Here $0_B$ denotes the chosen state, $V$ consists of terms touching $B$, and $\norm V_{\rm op}\le C$. All fields being varied for local work are inside $H_A$. The scalar in the pin is known and cancels from the work difference. Denote unshifted free energy of a matrix by $F$.

\begin{proposition}\label{th:pin}
For $t>0$, $d_B=2^{|B|}$ and for any size or norm of the untouched bath,
\[
 0\le F(H_{00})-F(H_t)\le
 \epsilon_t:=\frac{2C^2}{t}+\beta^{-1}\log\big[1+(d_B-1)e^{-\beta(t/2-2C)}\big].
\]
The full work between two fields supported in $S$ at this fixed pin differs from the conditional patch work by at most $\epsilon_t$.
\end{proposition}
\begin{proof}
Put $P_0=|0_B\rangle\langle0_B|\otimes\id_A$ and $Q_0=\id-P_0$. After removing the pin and $\id_B\otimes H_{00}$, the $P_0P_0$ block is zero, the $Q_0Q_0$ block is bounded below by $-2C Q_0$, and the off-diagonal block has norm at most $C$. For any $a>0$, the two off-diagonal blocks together are bounded below by $-aP_0-(C^2/a)Q_0$ in quadratic form, by completing a square. Use $N_B\ge Q_0$ and $a=2C^2/t$ to obtain
\[
 H_t\ge \id_B\otimes H_{00}-aP_0+(t/2-2C)Q_0 .
\]
For $C=0$ take a limit or factor the partition sum directly. Eigenvalue monotonicity bounds the trace of the exponential, with no claim that the exponential is operator monotone. Thus
\[
 \tr e^{-\beta H_t}\le\tr e^{-\beta H_{00}}
 \big[e^{\beta a}+(d_B-1)e^{-\beta(t/2-2C)}\big].
\]
Conversely the Gibbs variational principle applied to the trial state supported on $P_0$ with its $A$ marginal the Gibbs state of $H_{00}$ gives $F(H_t)\le F(H_{00})$. These two bounds give the stated interval. After pinning, two-locality and the boundary cut imply $H_{00}=H_{S,s}+H_{E,s}+c_s\id$, a sum on disjoint factors. The exterior free energy and $c_s$ are constant across the two fields. Both endpoint free-energy errors lie in $[0,\epsilon_t]$, so their difference has magnitude at most $\epsilon_t$.
\end{proof}
\begin{figure}[tbp]
\centering\includegraphics[width=0.98\linewidth]{figures/patch.pdf}
\caption{\textbf{Isolating three spins without removing their bath.} (A) In the seven-site test the two square sites are pinned to the indicated $Z$ signs; controls vary only on the three central sites. (B) At $\beta=0.8$, the points give the largest absolute work bias on the 140 interior fields at each pin energy. They compare the full Gibbs trace to the conditional patch, not fitted coefficients.}\label{fig:patch}
\end{figure}
Only the terms touching the boundary contribute to $C$. At fixed patch size and bounded degree, a uniform local coupling bound makes $C$ independent of the total bath size. Figure~\ref{fig:patch} illustrates the distinction on a finite chain. This is a bound on work values. Differentiating it need not bound magnetization error or the conditioning of a parameter fit.
\section{When finite patch gauges glue}\label{s:glue}
Theorem~\ref{th:diag} classifies a field-independent diagonal equivalence when there is one. The generic full Hermitian fibres of the three-site path and the triangle are unknown. We isolate precisely which finite assertion would suffice. For an oriented edge, block its coupling as
\[
 J=\begin{pmatrix} A&v\\w^T&J^{zz}\end{pmatrix},\qquad
 \chi(J)=\det(v,Aw),\qquad A\in\R^{2\times2},\ v,w\in\R^2 .
\]
Choose one orientation per edge and keep it fixed. Under on-site rotations $A\mapsto R_i A R_j^T,\ v\mapsto R_i v,\ w\mapsto R_j w$, so $\chi$ is invariant. Entrywise conjugation reflects each transverse frame by $C_y=\diag(1,-1)$ and reverses the sign of $\chi$. This polynomial is not identically zero: $A=\diag(1,2), v=(1,0)^T,w=(0,1)^T$ gives $\chi=2$. This is a function of coefficients, not a new experimentally measured quantity.

\begin{theorem}[Conditional global reduction]\label{th:glue}
Assume that \emph{on both} the three-site path and triangle, for a generic traceless two-local target, every traceless Hermitian competitor on the same labelled graph with equal longitudinal work belongs to its $\mathcal G$ orbit. This includes competitors that are not generic. Then for every finite connected graph with at least three sites the same classification holds for a generic target within its graph class.
\end{theorem}
\begin{proof}
Select the connected induced triple spanned by each pair of incident edges. Choose one arbitrary configuration of its exterior boundary. Impose the finite list of genericity conditions that the scalar-free conditional triples lie in the assumed good sets and $\chi\ne0$ on each physical edge. The first list is generic by the surjectivity in the proof of Theorem~\ref{th:local}. The second is generic because the edge tensors are free parameters. Equal work on the graph implies equality of work increments at any fixed boundary pin, by analyticity and subtraction of a common reference for each model. Take the pinning limit in Proposition~\ref{th:pin}, separately in each model. This yields equality of the two conditional work functions on each selected triple. The exterior constants need not agree: subtract the normalized trace of each conditional triple before applying the hypothesis. This changes no work, edge tensor or one-body coefficient.

By hypothesis there exist patchwise rotations and a bit $\varepsilon_S$ indicating whether conjugation is needed. The physical edge tensor is not changed by exterior pinning. Therefore $\chi(J'_{ij})=(-1)^{\varepsilon_S}\chi(J_{ij})$ on each internal edge. Two patches sharing an edge have the same bit. The relation that two edges belong to one selected triple contains every incident edge pair, and the line graph of a connected graph is connected. Thus all patches have the same bit. Remove this one conjugation. On each edge both mixed vectors are nonzero since $\chi\ne0$. The map between its mixed vectors at each endpoint determines a unique planar rotation. Thus, at a fixed vertex the rotations agree for all patches sharing an incident edge and for all incident edge pairs, since their common triple contains both. There is one global rotation at each vertex. All edge tensors now match. The effective field at $i$ in a triple is its intrinsic vector plus $\sum_{j\notin S}J_{i|j}e_z s_j$, with $J_{i|j}$ oriented so that $i$ indexes its rows and only incident neighbours included. The latter sum is already known on both sides. Subtract it to recover each intrinsic vector, completing the proof.
\end{proof}
The converse reduction is immediate because the two triples are graphs in the class. Neither direction proves the base hypothesis. In particular one cannot silently restrict competing solutions to regular points.

\paragraph{An error bound for stitching, conditional on coefficient estimates.}
Suppose instead that for every selected patch its local edge tensors and effective single-site vectors are supplied within $\delta$ (Frobenius or Euclidean norm, per object) of one consistent patch orbit representative of the target. Patch rotations and bits may be unknown. Assume $\norm J_F\le M$, both mixed-vector norms are at least $m>0$, and $|\chi(J)|\ge\chi_*>0$ on every edge. Trilinearity and $\lvert\det(v,Aw)\rvert\le \norm v\,\norm A_{\rm op}\,\norm w$ give
\[
 |\widehat\chi-\chi|\le 3M^2\delta+3M\delta^2+\delta^3.
\]
If this bound is strictly smaller than $\chi_*$, the sign comparison on each shared oriented edge recovers the relative bit exactly. Select a root bit and bring all estimates to the same handedness. No approximate rotations are propagated along this overlap graph.

To see the continuous error bound, choose an anchor neighbour $a(i)$ at each vertex. The true canonical frame at $i$ is the frame in the selected handedness in which $v_{i|a(i)}$ points along positive $x$. A degree-one site needs just a patch containing its edge. For $j\ne a(i)$, use the induced triple on $i,j,a(i)$ to rotate its measured $v_{i|j}$ into the measured anchor frame. For the anchor edge itself use any selected triple containing it. Write the resulting estimate as $b_{i|j}$. For nonzero $u$, normalization obeys
\[
 \left\|\frac{\hat u}{\|\hat u\|}-\frac{u}{\|u\|}\right\|
 \le 2\frac{\|\hat u-u\|}{\|u\|}\quad(\hat u\ne0).
\]
In two dimensions the operator norm of the difference between two rotations equals the norm of their difference on any fixed unit vector. Hence the estimated anchor rotation is within $2\delta/m$ of its true value. Applying it to the measured mixed vector gives $\norm{b_{i|j}-v^{\rm can}_{i|j}}\le A_0\delta$, where $A_0=1+2M/m$.

Take an arbitrary measured representative of $J_{ij}$ from a patch. At each endpoint rotate its measured mixed vector to the direction of $b_{i|j}$ or $b_{j|i}$. For $\delta<m/(4A_0)$ these directions exist and each endpoint rotation incurs at most $2(1+A_0)\delta/m$ error: normalize its source and its target and use the triangle inequality on their rotation matrices. Extending these planar rotations by the identity on $z$, telescope the two matrix factors acting on the exact edge, and add the measured edge error. In canonical frames the resulting tensor error is at most
\[
 E_0\delta,\qquad E_0=1+4M(1+A_0)/m .
\]
For the intrinsic one-site field, use a patch containing its anchor edge, rotate the measured conditional field into the anchor frame, then subtract exterior shifts using reconstructed edge tensors. If the conditional field norms are at most $M_c$ and the maximum degree is $\Delta$, its error is at most $(1+2M_c/m+\Delta E_0)\delta$. The constants have no graph diameter factor. The estimates are on \emph{input coefficients}, not on errors in a work experiment. We have not supplied the local orbit solver which would furnish these inputs.

\section{Quadratic loss of visibility near a real Hamiltonian}\label{s:visibility}
Even if one has exact local rank, regular transverse fields and well separated edge singular values need not keep work sensitive to phase. Use coefficient Euclidean distance, minimized over $\mathcal G$, as the distance $d_{\mathcal G}$ between traceless Hamiltonians on a fixed graph. The norm $\|\cdot\|_{\rm op}$ below is instead Hilbert-space operator norm.

\begin{theorem}\label{th:visibility}
Let $H_\epsilon=H_0+\epsilon Q$ with $\bar H_0=H_0$ and $Q$ Hermitian with $\bar Q=-Q$. At every positive inverse temperature and for all $\epsilon\ge0$,
\[
 \sup_{h\in\R^n}|W_{H_{2\epsilon}}(h)-W_{H_\epsilon}(h)|
       \le \tfrac32\beta\norm Q_{\rm op}^2\epsilon^2 .
\]
There is a three-site path family of this type for which $d_{\mathcal G}(H_\epsilon,H_{2\epsilon})\ge c\epsilon$ at small positive $\epsilon$, with uniformly bounded coefficients, transverse one-site norms bounded below, and uniformly separated singular values of every transverse edge block. Both models can be taken locally regular.
\end{theorem}
\begin{proof}
Conjugation makes the free energy at fixed real $h$ even in $\epsilon$. Let $\rho$ be the corresponding Gibbs state and $f(\epsilon)=F_{H_\epsilon}(h)$. Differentiating the exponential under the trace, first cyclically and then using its integral differential, gives
\[
 f''(\epsilon)=-\beta\left[
 \int_0^1\tr(\rho^s Q\rho^{1-s}Q)\,ds-(\tr\rho Q)^2\right].
\]
The bracket is nonnegative: its diagonal part in a $\rho$ eigenbasis is a classical variance and off-diagonal terms have positive coefficients. The coefficient of $|Q_{ij}|^2$ in the integral is the logarithmic mean of the two eigenvalues of $\rho$, at most their arithmetic mean. Thus the bracket is bounded above by $\tr(\rho Q^2)\le\norm Q_{\rm op}^2$. Since $f'(0)=0$, integration puts $f(2\epsilon)-f(\epsilon)$ in the interval $[-3\beta\norm Q_{\rm op}^2\epsilon^2/2,0]$. The bound is field independent, so subtracting the corresponding reference increment costs only the length of that interval.

For the separation take the integer path witness of Section~\ref{s:local} divided by five, and scale precisely the coefficients of words containing an odd number of $Y$ letters by $\epsilon$. Its three intrinsic vectors are $(1,2\epsilon,2)/5$, $(4,-4\epsilon,3)/5$, and $(-2,-\epsilon,-3)/5$. Both edges in their listed orientation have
\[
 J(\epsilon)=\tfrac15
 \begin{pmatrix}1&2\epsilon&2\\4\epsilon&-4&3\epsilon\\-2&-\epsilon&-3\end{pmatrix}.
\]
At zero the gaps of the two transverse singular values are $3/5$ and the one-site transverse norms are $1/5,4/5,2/5$. All persist with strictly positive margins. Directly $\chi(J(\epsilon))=(-2\epsilon+6\epsilon^3)/125$. Thus for $0<\epsilon\le1/10$ the two absolute chiralities differ by $(2\epsilon-42\epsilon^3)/125\ge\epsilon/125$. On a coefficient ball of radius $R$ the cubic $\chi$ is $3R^2$-Lipschitz by telescoping its factors. Its absolute value is invariant under $\mathcal G$, whose actions are isometries of this ball. On a fixed ball containing the small-parameter family, taking the infimum over the group gives $d_{\mathcal G}\ge\epsilon/(375R^2)$. The identity alignment gives the matching order upper bound $\epsilon$ times the Euclidean coefficient norm of $Q$.

Finally the path moment minor, considered on the \emph{unscaled} integer line, is a polynomial nonzero at $\epsilon=1$. Dividing all coefficients by five only requires dividing the eight witness fields by five as well: every row of moment order $m$ is then multiplied by $5^{1-m}$. Thus local regularity holds off finitely many parameters on the scaled line, including simultaneous choices at $\epsilon$ and $2\epsilon$ tending to zero. If a further proper algebraic exceptional locus contains the line, choose perturbations of coefficient size $O(\epsilon^3)$ outside it for both models. The orbit distance changes by at most the sum of the perturbation sizes. The work changes uniformly by $O(\epsilon^3)$ because the variational formula makes free energy operator-norm Lipschitz, and the finite-dimensional norms are equivalent here. The unperturbed pair already satisfies the stated bound and local regularity. The optional perturbation preserves the linear separation and fixed margins; it adds at most $O(\epsilon^3)$ to the quadratic work bound.
\end{proof}
\begin{figure}[tbp]
\centering\includegraphics[width=0.98\linewidth]{figures/visibility.pdf}
\caption{\textbf{Work has a quadratic upper bound; an invariant separates linearly.} (A) Dots give the maximum work difference between $H_\epsilon$ and $H_{2\epsilon}$ over 160 sampled fields at $\beta=0.7$, using a zero reference. The dashed curve is the uniform upper bound from Theorem~\ref{th:visibility}, not a fit. (B) For the same path, diamonds are the exact differences in absolute edge chirality; the dashed lower bound holds for $0<\epsilon\le0.1$. This invariant bounds orbit separation through its Lipschitz constant; it does not equal orbit distance.}\label{fig:visibility}
\end{figure}
No uniform inverse H\"older estimate of exponent greater than $1/2$ can depend only on such coefficient upper bounds and transverse lower bounds: its proposed right side would be $O(\epsilon^{2\alpha})$ while the left side is at least $c\epsilon$. This does not establish a positive square-root inverse estimate, nor does it preclude a well-conditioned inverse on a smaller set separated from additional degeneracies. A bound on $|\chi|$ rules out this particular example, not all mechanisms for poor conditioning.
\section{What the finite data do and do not settle}
\paragraph{Loss in linear projection of principal minors.}
On three spins, write $\ell_x=\lambda-h\cdot x$ for the eight cube vertices. Multilinearity in the diagonal shifts gives
\[
 \det(\lambda\id-D(h)-H)=\sum_{S\subseteq\{-1,1\}^3}
             (-1)^{|S|}\det H[S]\prod_{x\notin S}\ell_x .
\]
The homogeneous degrees distinguish the minor orders but not all the minors at a given order. For each $k$ form a matrix with columns indexed by the $k$-subsets $S$, rows indexed by monomials in $(\lambda,h_1,h_2,h_3)$ of degree $8-k$, and entries the corresponding coefficients of $\prod_{x\notin S}\ell_x$. Multiplication of these linear forms followed by rational row reduction gives
\begin{center}\small
\begin{tabular}{lrrrrrrrr}
\toprule
Order $k$ &1&2&3&4&5&6&7&8\\
\midrule
Number of minors&8&28&56&70&56&28&8&1\\
Rank over $\mathbb Q$ &8&28&44&35&20&10&4&1\\
Nullity&0&0&12&35&36&18&4&0\\
\bottomrule
\end{tabular}
\end{center}
The companion control also reduces each coefficient matrix modulo $1000003$ and checks equality with its rational rank. The $12$ missing directions at order three invalidate any argument which first reads off every three-point phase product by linear inversion. They do not supply twelve physical ambiguities: arbitrary minor arrays need not be realized by any Hermitian two-local matrix.

\paragraph{Tests of global fibres.}
The companion computational data include the multistart outputs and finite-Jacobian rank controls. In gauge-fixed fits of the full coefficients to spectra on ten training and twenty held-out fields, $11/16$ path starts and $3/16$ triangle starts reached the target orbit or its conjugate to numerical precision. The remaining starts had nonzero residuals. A more restricted test fixed the diagonals and off-diagonal magnitudes, quantities already justified by \eqref{eq:magn}, fixed three anchor phases of single flips at the all-zero bit string, and fitted the other phases subject to graph locality and spectra at twelve fields. At forty held-out fields, $33/48$ path fits and $31/48$ triangle fits met both thresholds ($10^{-8}$ for spectral errors and forbidden Pauli coefficients). All those fits were within $1.1\times10^{-11}$ of the target or its aligned conjugate in normalized Frobenius norm. A different targeted test put weak transverse fields of relative size $0.05$, $0.01$ and $0.002$ on an otherwise fixed triangle. Twenty-four starts per size sampled the parity orbit of the unperturbed triangle. All 72 ended within $3.0\times10^{-10}$ of the target or its aligned conjugate. None of these multistart experiments counts separated algebraic solutions or addresses global initialization from work data.

\paragraph{Work on an actual coupled patch.}
To test finite pinning, use a synthetic seven-site path with a central three-site patch and its two boundary spins pinned. The full $128$-dimensional Gibbs trace is used for every measured work increment at $\beta=0.8$. The local fit uses a zero reference and 140 interior fields. The chosen initial point is the true gauge-fixed coefficient vector plus independent Gaussian perturbations of standard deviation $0.01$.
\begin{center}\small
\begin{tabular}{rrr}
\toprule Pin energy $t$ & Maximum patch work bias & Maximum coefficient error\\
\midrule
100 & $6.70\times10^{-4}$ & $7.05\times10^{-3}$\\
1000 & $7.28\times10^{-5}$ & $9.73\times10^{-5}$\\
10000 & $7.36\times10^{-6}$ & $6.43\times10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}
For the $140$ rows $\partial_\theta[F(h)-F(0)]$ in gauge-fixed coordinates, the smallest singular value after division of the Jacobian by $\sqrt{140}$ was $8.21\times10^{-5}$. This is noiseless, near-basin reconstruction, with strong pins. It tests forward isolation in the presence of the bath, not its experimental affordability. Independently, at $\beta=0.7$ finite free-energy and spectral Jacobians gave the same numerical ranks (relative singular-value threshold $10^{-10}$) for a dimer, three-site path and triangle, four-site path and star, and five-site path: $12,24,33,35,35,46$, respectively. The exact minors rather than these numerical ranks support the local theorem.

\paragraph{Coefficient stitching and visibility.}
Tests with independently rotated and possibly conjugated oracle patches on graphs of $7$, $31$ and $101$ sites agreed to below $1.6\times10^{-15}$ without coefficient noise. At $10^{-4}$ bounded error per input object, the maximum edge-tensor errors were about $2.4$--$2.6\times10^{-4}$, and the maximum on-site vector errors were $2.3$--$4.1\times10^{-4}$; all relative bits were correctly assigned. These are tests downstream of a putative patch inverse. They do not use measured work. In contrast, a direct finite-field check of the path in Theorem~\ref{th:visibility} at $\beta=0.7$ used 160 random fields and a zero reference:
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$\epsilon$ & Max.\ work difference & Divided by $\epsilon^2$ & $24$th singular value\\
\midrule
$10^{-1}$ & $1.343\times10^{-2}$&1.343&$5.217\times10^{-5}$\\
$10^{-2}$ & $1.348\times10^{-4}$&1.348&$5.217\times10^{-6}$\\
$10^{-3}$ & $1.348\times10^{-6}$&1.348&$5.217\times10^{-7}$\\
\bottomrule
\end{tabular}
\end{center}
The last column uses rows $\partial_\theta[F(h)-F(0)]$ divided by $\sqrt{161}$: the design includes the identically zero reference row. These are absolute singular values of that scaled matrix, not ratios to its largest singular value or claims about other designs. The two orders are compared in Figure~\ref{fig:visibility}. The analytic upper bound, unlike these samples, is uniform over all fields. No statistical rate follows without a sampling model.

\section{Relation to earlier inverse problems}
Burgarth and Ajoy \cite{burgarth} use static Zeeman markers and spectral shifts in a tight-binding setting, with additional perturbations for broader networks. Lupi and Lado \cite{lupi} study learning interacting quantum magnets from impurity-induced magnetization profiles. Static longitudinal perturbations as a way to probe couplings are thus not new. Murta and Fern\'andez-Rossier \cite{murta} identify bilinear spin couplings from their conjugate spin correlators. Learning from Gibbs-state copies \cite{haah} or general local expectations \cite{artym} provides access to more than work in longitudinal fields. Such data are not an input here.

Cotler, Penington and Ranard \cite{cotler} use locality and algebraic witnesses to study what a spectrum can determine. The separation between tangent rigidity and a classification of dual Hamiltonians is already explicit there. Gong et al.\ \cite{gong} analyze restricted-control dynamical learning, including locality constraints on diagonal gauges. Time evolution and preparation enter their observation model. Karakashian and Hen \cite{kar} analyze diagonal phase transformations and locality in connection with vanishing geometric phase. Theorem~\ref{th:diag} uses the two allowed double flips on each physical edge and an intrinsic single flip to give a finite classification for the present two-local model. Schmidt and Luban \cite{schmidt} exhibit isospectral Heisenberg systems, with ambiguities in uniform-field thermodynamics. The transverse-free family above preserves the spectra even under independently chosen fields. Principal-minor equivalences \cite{minor} concern a different set of polynomial observations. Applying a full-minor reconstruction theorem to the restricted pencil would require first resolving the missing information displayed above. Finally, quantum limits on estimating couplings from thermal states \cite{garcia} concern a different level of access from the fixed real-control work functional in Theorem~\ref{th:visibility}.

The remaining finite question has a precise form. Even for a generic three-site target on one of the two support graphs, it is not known here whether every \emph{two-local Hermitian solution on the same labelled graph} to its pencil identity belongs to its rotation/conjugation orbit. Without that support restriction, arbitrary diagonal unitaries already give isospectral pencils; their outputs need not be two-local. A second, logically separate question is whether finite fields admit a useful certified inverse after imposing an explicit phase-visibility margin. An isolated set of exact fits or a nonvanishing moment minor answers neither question.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with the mathematical derivations, literature analysis, and critique. Astra 6.2 assisted with preparation of this manuscript. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}